\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\OPTe}{\operatorname{OPT}_{\mathrm{exp}}}

\newcommand{\cost}{\operatorname{cost}}
\newcommand{\depth}{\operatorname{depth}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert_2}
\newcommand{\gstar}{\gamma}
\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\title{A $\sqrt{17/2}$ Lower Bound for Depth Reduction\protect\\
in Explainable Planar $k$-Center Clustering}
\author{Yuran Xiu\\
Institute for Interdisciplinary Information Sciences, Tsinghua University\\
\texttt{xiuyr23@mails.tsinghua.edu.cn}}
\date{15 October 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that the factor-$2$ lower bound for depth reduction in explainable
planar $k$-center clustering is not tight. For every integer $k\ge2$, an
explicit set of $4k$ distinct integer points has both ordinary and explainable
$k$-center radius one, while every axis-parallel threshold tree with at most
$k$ nonempty leaves and depth less than $k-1$ has radius at least
$\sqrt{17/2}$. Thus, for every fixed depth multiplier $H$ and every
$C<\sqrt{17/2}$, arbitrarily large instances admit no such tree of depth at
most $H\lceil\log_2(k+1)\rceil$ and radius at most $C$ times the optimal
explainable radius. The point set is a rescaled tail of the ladder of Deng,
Gavva, Karthik, Patel, and Srinivasan. The strengthened analysis uses a
four-color packing bound and the exact cluster budget to prove rigidity of
every sufficiently small-diameter partition, without an explainability
assumption. The complete infinite-family theorem and its unbounded-size
corollary have been checked in Lean. The existence of a larger universal
constant for logarithmic-depth explanations remains unresolved.
\end{abstract}

\section{Introduction}

An explainable clustering assigns each data point to a leaf of a decision
tree whose tests compare a single coordinate with a threshold. The leaf's
root-to-leaf path supplies an explanation of the assignment. This model was
studied for $k$-means and $k$-medians by Dasgupta et al.~\cite{DFMR20}, and
for $k$-center by Laber and Murtinho~\cite{LM21}. Requiring short explanations
adds a depth constraint to the usual cluster budget. Laber, Murtinho, and
Oliveira~\cite{LMO22} studied depth-sensitive objectives and algorithms;
the maximum-depth requirement considered here is a worst-case condition on
every explanation.

Deng et al.~\cite{DGGPS26} introduced the price of depth reduction: the
cost of the best explanation of a prescribed depth, relative to the best
explanation without a depth constraint. They proved unbounded losses in the
plane for $k$-means and $k$-median, and a lower bound approaching $2$ for
$k$-center. The latter result is their Theorem~4.1. In the WADS 2023 open
problem collection, Deng explicitly asked whether the factor-$2$ lower
bound for explainable $k$-center depth reduction is tight
\cite[Open Problem~6]{WADS23}. Open Problem~1 of
\cite[Section~5.3]{DGGPS26} asks for a shallow explanation with factor $2$,
or at least with some constant independent of $k$.

We give a negative answer to the factor-$2$ question. The lower bound is
\[
  \gstar:=\frac{\sqrt{34}}2=\sqrt{\frac{17}{2}}>2.
\]
Our construction comes directly from the published ladder: remove its first
two exceptional clusters, rescale, and use the number of remaining clusters
as the budget. The contribution is the stronger rigidity analysis of this
tail and the resulting depth-reduction obstruction. We make no claim that
the underlying ladder geometry is new. Nor does a lower bound of
$\gstar$ settle the broader question of whether a larger absolute constant
is possible.

The proof has two parts. First, four well-separated color classes imply
that every cluster of diameter below $\sqrt{34}$ contains at most four
points. With $4k$ points and at most $k$ clusters, every cluster must
therefore contain exactly four points. Two boundary points then force the
first diamond to remain intact. A coordinate swap and translation permit
induction. Second, the projection intervals of the intact diamonds force
every nontrivial threshold cut to remove an endpoint diamond. This requires
depth $k-1$. Both arguments apply to every $k$, rather than to a finite
collection of computed instances.

\section{Model and results}\label{sec:model}

All distances are Euclidean distances in $\R^2$. An ordinary clustering of
a nonempty finite set $X$ into at most $k$ clusters is a partition
$\mathcal P$ of $X$ into at most $k$ nonempty parts, with a center
$z_A\in\R^2$ assigned to each $A\in\mathcal P$. Its radius is
\[
  \cost(\mathcal P,z;X)
  :=\max_{A\in\mathcal P}\max_{p\in A}\norm{p-z_A}.
\]
Centers may lie anywhere in the plane, and different parts may use the same
center. We write $\OPT(X,k)$ for the infimum of these radii.

An axis-parallel threshold tree is a finite rooted binary tree. Each
internal node tests either $x<\theta$ or $y<\theta$, for an arbitrary real
$\theta$; points satisfying the inequality go left, and all other points
go right. Let $\ell_T(p)$ be the leaf reached by $p$. The nonempty leaf
sets form a partition of $X$. Given arbitrary centers $z_\ell\in\R^2$,
one for each leaf, define
\[
  \cost(T,z;X):=\max_{p\in X}\norm{p-z_{\ell_T(p)}}.
\]
Only leaves reached by at least one input point count toward the budget.
The depth $\depth(T)$ is the largest number of edges on a root-to-leaf
path, with depth zero for a single leaf. We allow empty branches and
redundant tests; Section~\ref{sec:depth} explains why they cannot improve
the lower bound. If unary internal nodes are allowed syntactically, they
can be contracted without affecting the assignments and without increasing
depth.

Let $\OPTe(X,k)$ be the infimum of $\cost(T,z;X)$ over trees with at most
$k$ nonempty leaves, with no depth restriction. This is the denominator for
the price of depth reduction. In particular it is not, by definition, the
ordinary optimum $\OPT(X,k)$. Our instances have both optima equal to one,
and both infima are attained.

For $j\ge0$, put $e_j=j\bmod 2$ and define
\begin{equation}\label{eq:construction}
  c_j=(2j+4e_j,\,2j-4e_j),\qquad
  Q_j=c_j+\{(1,0),(-1,0),(0,1),(0,-1)\},\qquad
  X_k=\bigcup_{j=0}^{k-1}Q_j.
\end{equation}

\begin{theorem}[Planar depth-reduction obstruction]\label{thm:main}
For every integer $k\ge2$, the set $X_k$ in
\eqref{eq:construction} has $4k$ distinct integer points and satisfies:
\begin{enumerate}[label=(\roman*),nosep]
\item $\OPT(X_k,k)=\OPTe(X_k,k)=1$;
\item a threshold tree with $k$ nonempty leaves and depth $k-1$ attains
radius one;
\item every threshold tree $T$ with at most $k$ nonempty leaves and
$\depth(T)<k-1$, with any assigned leaf centers $z$, satisfies
\[
  \cost(T,z;X_k)\ge\gstar=\sqrt{17/2}.
\]
\end{enumerate}
The optimum equalities and the radius-one witness also hold for $k=1$.
\end{theorem}

To state the logarithmic consequence with explicit quantifiers, let
\[
  L(n):=\min\{h\in\N:n\le2^h\}\quad(n\ge1).
\]
Thus $L(n)=\lceil\log_2 n\rceil$.

\begin{corollary}[Arbitrarily large logarithmic-depth obstructions]
\label{cor:log}
For every $H\in\R$, every $C<\gstar$, and every $K\in\N$, there is an
integer $k\ge\max\{2,K\}$ such that $|X_k|=4k$,
$\OPT(X_k,k)=\OPTe(X_k,k)=1$, and no threshold tree with at most $k$
nonempty leaves satisfies both
\[
 \depth(T)\le H L(k+1)
 \qquad\text{and}\qquad
 \cost(T,z;X_k)\le C\,\OPTe(X_k,k).
\]
In particular, no universal factor-$2$ guarantee is possible with any fixed
logarithmic-depth multiplier.
\end{corollary}

The conclusion concerns the exact leaf budget. It gives no lower bound for
a model that is allowed additional nonempty leaves. It also gives no
impossibility result for a factor $C\ge\gstar$.

\section{The ladder and its separated color classes}\label{sec:geometry}

Write
\[
 R=(1,0),\quad L=(-1,0),\quad U=(0,1),\quad D=(0,-1),
\]
and use $R_j,L_j,U_j,D_j$ for the corresponding points of $Q_j$. The first
three centers are $(0,0)$, $(6,-2)$, and $(4,4)$. Every $Q_j$ has enclosing
radius exactly one: the center $c_j$ gives radius one, and the antipodal
pair $R_j,L_j$ has distance two.

The construction's relation to \cite[Section~4.1]{DGGPS26} is exact. Take
the source construction with $k+2$ clusters, retain
$C_3,\ldots,C_{k+2}$, and apply
\begin{equation}\label{eq:source-map}
  (x,y)\longmapsto(2x,\,2y-5).
\end{equation}
The first two retained centers become $(0,0)$ and $(6,-2)$; the source's
two-step translation becomes $(4,4)$. Its half-unit diamonds therefore
become exactly $Q_0,\ldots,Q_{k-1}$. The budget in this paper is $k$, not
$k+2$. We analyze the retained tail, and do not assert the strengthened
bound for the original unmodified source instance.

\begin{lemma}[Distinctness]\label{lem:distinct}
The sets $Q_j$ are pairwise disjoint and each has four points. Consequently
$|X_k|=4k$.
\end{lemma}
\begin{proof}
For $i<j$, let $m=j-i$. If $m$ is even, then
$c_j-c_i=(2m,2m)$, and $m\ge2$, so each center-coordinate difference is at
least four. If $m$ is odd, one center-coordinate difference is $2m+4\ge6$.
The offsets of two diamond points can change any coordinate difference by
at most two. Thus a point of $Q_i$ cannot equal a point of $Q_j$. The four
offsets within a diamond are distinct.
\end{proof}

Number the types $R,L,U,D$ by $s=0,1,2,3$ and color the point of type $s$
in $Q_j$ by
\begin{equation}\label{eq:color}
  \chi(j,s)=(j+s)\bmod4.
\end{equation}

\begin{lemma}[Color separation]\label{lem:color}
Distinct points with the same color have squared distance at least $34$.
\end{lemma}
\begin{proof}
Points in one diamond have different colors. Consider indices $i<j$ with
$m=j-i$. Equal colors require the type at index $j$ to be $s-m$ modulo
four when the type at index $i$ is $s$.

For $m=1$, the center displacement is $(6,-2)$ if $i$ is even, and $(-2,6)$
if $i$ is odd. Direct substitution of the four offsets gives the following
squared distances:
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Type in $Q_i$ & $R$ & $L$ & $U$ & $D$\\
\midrule
$i$ even, $m=1$ & 34 & 68 & 34 & 36\\
$i$ odd, $m=1$  & 34 & 36 & 34 & 68\\
$m=2$           & 34 & 34 & 34 & 34\\
\bottomrule
\end{tabular}
\end{center}
The third row follows from center displacement $(4,4)$ and type difference
two. For example, its first entry is
$\norm{(4,4)+U-R}^2=3^2+5^2=34$.

For even $m\ge4$, both point-coordinate differences are at least
$2m-2\ge6$, so the squared distance is at least $72$. For odd $m\ge3$,
one center-coordinate difference is $2m+4$, and the corresponding
point-coordinate difference is at least $2m+2\ge8$. Its square alone
exceeds $34$. This covers every pair of indices.
\end{proof}

The suffix of the ladder reproduces the whole family. The isometry
\begin{equation}\label{eq:shift}
  \Phi(x,y)=(y+2,\,x-6)
\end{equation}
satisfies $\Phi(c_{j+1})=c_j$ and permutes the four offsets by swapping
coordinates. Hence
\begin{equation}\label{eq:suffix}
  \Phi(Q_{j+1})=Q_j,\qquad
  \Phi(X_k\setminus Q_0)=X_{k-1}.
\end{equation}
This isometry preserves Euclidean distances and takes axis-parallel
threshold tests to axis-parallel threshold tests.

\section{Rigidity of all small-diameter partitions}\label{sec:rigidity}

\begin{theorem}[Partition rigidity]\label{thm:rigidity}
For every $k\ge1$, every partition of $X_k$ into at most $k$ nonempty parts
of diameter strictly less than $\sqrt{34}$ is
$\{Q_0,\ldots,Q_{k-1}\}$, up to the order of its parts.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:color}, a part contains at most one point of each color,
and hence at most four points. There are $4k$ points and at most $k$ parts.
It follows that there are exactly $k$ parts and every part has exactly four
points.

We first force $Q_0$ to be a part. The squared distances from
$L_0=(-1,0)$ and $D_0=(0,-1)$ to the next two diamonds are:
\begin{center}
\begin{tabular}{lrrrr|rrrr}
\toprule
 & $R_1$ & $L_1$ & $U_1$ & $D_1$
 & $R_2$ & $L_2$ & $U_2$ & $D_2$\\
\midrule
$L_0$ & 68 & 40 & 50 & 58 & 52 & 32 & 50 & 34\\
$D_0$ & 50 & 26 & 36 & 40 & 50 & 34 & 52 & 32\\
\bottomrule
\end{tabular}
\end{center}
Columns whose index is at least $k$ are simply absent. These are the only
outside candidates at squared distance below $34$. Indeed, if $j\ge3$ is
odd, every point in $Q_j$ has $x$-coordinate at least $2j+3\ge9$, so its
$x$-coordinate distance from either $L_0$ or $D_0$ is at least nine. If
$j\ge3$ is even, then $j\ge4$ and every point in $Q_j$ has both
coordinates at least $2j-1\ge7$. Its $x$-coordinate distance from $L_0$
is at least eight, and its $y$-coordinate distance from $D_0$ is at least
eight. Thus the complete lists of outside points at squared distance
strictly below $34$ are
\begin{equation}\label{eq:neighbors}
 \begin{aligned}
  L_0 &: \quad L_2,\\
  D_0 &: \quad L_1,\ D_2,
 \end{aligned}
\end{equation}
again omitting nonexistent indices.

Let $A$ be the four-point part containing $L_0$. If $A$ has no point outside
$Q_0$, then $A=Q_0$. Otherwise \eqref{eq:neighbors} forces its only possible
outside point to be $L_2$. Among the three other points of $Q_0$, the
squared distances from $L_2$ to $R_0,U_0,D_0$ are respectively $20,18,34$.
Since $|A|=4$ and its diameter is strictly below $\sqrt{34}$, necessarily
\[
  A=\{L_0,R_0,U_0,L_2\}.
\]
The point $D_0$ lies in another part. Its three possible partners in $Q_0$
are already used by $A$, and its only possible outside partners are
$L_1,D_2$. Its part therefore has at most three points, contradicting the
four-point conclusion. We have proved that $Q_0$ is a part. This also
handles $k=1,2$, when some or all of the outside candidates are absent.

For $k=1$ the conclusion follows immediately. For $k\ge2$, remove the part
$Q_0$ and apply $\Phi$ from \eqref{eq:shift}. The remaining $k-1$ parts
partition $X_{k-1}$, preserve their diameters, and have the required budget.
Induction implies that they are its original diamonds. Pulling them back
under $\Phi$ completes the proof.
\end{proof}

\begin{corollary}[Radius rigidity]\label{cor:radius-rigidity}
Every ordinary clustering of $X_k$ into at most $k$ nonempty parts with
radius less than $\gstar$ has parts $Q_0,\ldots,Q_{k-1}$.
\end{corollary}
\begin{proof}
If a part has center $z$ and radius at most $r<\gstar$, then for any two
points $p,q$ in it,
$\norm{p-q}\le\norm{p-z}+\norm{q-z}\le2r<\sqrt{34}$.
Apply Theorem~\ref{thm:rigidity}.
\end{proof}

\section{The depth forced by intact diamonds}\label{sec:depth}

Call a threshold cut \emph{clean} if it does not split any $Q_j$. It is
\emph{nontrivial} on $X_k$ if both sides receive input points. The closed
projection intervals of $Q_j$ are
\begin{equation}\label{eq:intervals}
 I_j^x=[2j+4e_j-1,\,2j+4e_j+1],\qquad
 I_j^y=[2j-4e_j-1,\,2j-4e_j+1].
\end{equation}
Both endpoints of each interval are attained by points of that diamond.

\begin{lemma}[Clean cuts remove an endpoint]\label{lem:clean}
For $k\ge2$, every nontrivial clean axis-parallel threshold cut of $X_k$
separates either $Q_0$ from all the other diamonds or $Q_{k-1}$ from all
the other diamonds.
\end{lemma}
\begin{proof}
Two projection intervals that touch or overlap cannot be put wholly on
opposite sides of a threshold. More explicitly, if one cluster is wholly
on the $u<\theta$ side and another wholly on the $u\ge\theta$ side, then
their attained endpoints satisfy
$\max I<\theta\le\min J$, so $\max I<\min J$. Reversing the roles gives
the same necessary strict gap in the reverse order. This argument applies
to all real thresholds, including thresholds equal to input coordinates.

The projection centers divided by two are
\[
  a_j=j+2e_j \quad\text{on the $x$-axis},\qquad
  b_j=j-2e_j \quad\text{on the $y$-axis}.
\]
Listing the even and odd indices separately gives the following sorted
sets, where $\{a,\ldots,b\}$ is empty if $a>b$:
\begin{equation}\label{eq:sorted}
\begin{array}{c|l|l}
 & \{a_j:0\le j<k\} & \{b_j:0\le j<k\}\\ \hline
k=2m
 & \{0\}\cup\{2,\ldots,2m-1\}\cup\{2m+1\}
 & \{-1,\ldots,2m-2\}\\[2pt]
k=2m+1
 & \{0\}\cup\{2,\ldots,2m+1\}
 & \{-1,\ldots,2m-2\}\cup\{2m\}.
\end{array}
\end{equation}
The first row holds for $m\ge1$ and the second for $m\ge1$. Consecutive
integers in these sets represent actual centers separated by two; their
unit-half-width projection intervals touch. Therefore no clean cut can
separate diamonds within such a consecutive run.

The value $0$ isolated on the left of the $x$ list belongs to $Q_0$. For
even $k$, the isolated rightmost $x$ value $2m+1$ belongs to $Q_{k-1}$;
for odd $k$, the isolated rightmost $y$ value $2m$ belongs to $Q_{k-1}$.
These are the only gaps. A threshold is monotone in the tested coordinate,
so any nontrivial clean cut must occur at one of these gaps and has the
claimed form. For $k=2$, the $x$ list is $\{0,3\}$ and the $y$ intervals
touch; the same conclusion holds.
\end{proof}

\begin{lemma}[Exact depth for the diamond partition]\label{lem:depth}
For every $k\ge1$, the partition $\{Q_0,\ldots,Q_{k-1}\}$ is realized by a
threshold tree with $k$ nonempty leaves and depth $k-1$. Every threshold
tree whose nonempty leaf sets are these diamonds has depth at least $k-1$.
\end{lemma}
\begin{proof}
For existence, the case $k=1$ is one leaf. For $k\ge2$, the cut $x<2$
separates $Q_0$, whose $x$-coordinates are at most one, from every other
diamond. The latter coordinates are at least three (and at least five if
only $Q_1$ remains). By \eqref{eq:suffix}, their image under $\Phi$ is
$X_{k-1}$. Pull back an inductively constructed tree on that image. The
left child is a leaf, the right subtree has depth $k-2$, and the resulting
tree has $k$ nonempty leaves and depth $k-1$.

For the lower bound, empty subtrees and trivial tests may first be pruned.
At any node receiving input in only one child, replace the node by that
child's subtree; discard its empty sibling. Repeating this operation
terminates because the tree is finite. The nonempty leaf partition is
unchanged, and depth does not increase. It suffices to lower-bound the
depth of the resulting tree, in which every internal node reached by input
splits its input nontrivially.

We induct on $k$. The claim is immediate for $k=1$. For $k\ge2$, the root
is a nontrivial clean cut: splitting a diamond at the root would prevent it
from being a single leaf set. Lemma~\ref{lem:clean} shows that one child
receives either $Q_0$ or $Q_{k-1}$ alone, and the other receives the
remaining $k-1$ diamonds. Removing $Q_{k-1}$ leaves $X_{k-1}$ exactly;
removing $Q_0$ leaves a set mapped to $X_{k-1}$ by $\Phi$. In either case,
the other child's tree realizes the diamond partition of a congruent copy
of $X_{k-1}$, so its depth is at least $k-2$. The full tree has depth at
least $k-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Distinctness and cardinality are Lemma~\ref{lem:distinct}. The tree in
Lemma~\ref{lem:depth}, with center $c_j$ at the leaf containing $Q_j$,
attains radius one. This is also a feasible ordinary clustering.

Conversely, suppose an ordinary clustering with at most $k$ nonempty
parts has radius $r<1$. Since $1<\gstar$,
Corollary~\ref{cor:radius-rigidity} forces its parts to be the $Q_j$.
Their antipodal pairs have distance two, so no assigned center can have
radius below one on any of these parts. This contradiction proves the
ordinary lower bound one, and hence the explainable lower bound one as
well. The explicit witness proves attainment of both optima.

Finally, if a threshold tree with at most $k$ nonempty leaves had radius
less than $\gstar$, its leaf partition would be the original diamonds by
Corollary~\ref{cor:radius-rigidity}. Lemma~\ref{lem:depth} would then force
depth at least $k-1$. Taking the contrapositive yields the non-strict radius
lower bound in part~(iii). All arguments for the optimum and its witness
also apply to $k=1$.
\end{proof}

\section{Logarithmic depth and the scope of the obstruction}

\begin{lemma}\label{lem:log}
For every real $H$ and natural number $K$, there exists
$k\ge\max\{2,K\}$ with $H L(k+1)<k-1$.
\end{lemma}
\begin{proof}
Choose an integer $N>\max\{H,K\}$, put $m=N+4$, and let $k=2^m-1$.
For every integer $m\ge4$, one has $2^m\ge m^2$. The base case is equality
at four; the induction step follows from
$2m^2\ge(m+1)^2$ for $m\ge4$. In particular, our $k$ is at least
$\max\{2,K\}$, and $L(k+1)=L(2^m)=m$. Since $H<m-4$ and $m\ge4$,
\[
 H L(k+1)=Hm<m(m-4)<m^2-2\le2^m-2=k-1.
\]
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:log}]
Choose $k$ from Lemma~\ref{lem:log}. Every tree obeying the stated depth
bound then has depth strictly below $k-1$. Theorem~\ref{thm:main} gives
radius at least $\gstar$. Since $\OPTe(X_k,k)=1$ and $C<\gstar$, it cannot
also have radius at most $C\OPTe(X_k,k)$. The parameter $K$ was arbitrary,
so the counterexamples have unbounded size. Finally $2<\gstar$ follows
from $4<17/2$.
\end{proof}

The comparison uses the explainable optimum of the same instance and the
same cluster budget, as in the price of depth reduction of
\cite{DGGPS26}. The equality of ordinary and explainable optima is a
property proved for this family, not a change of denominator. The source
uses $k$-leaf trees; a lower bound for at most $k$ nonempty leaves also
applies to that requirement. On these instances the denominator is one
under either convention because the witness already has exactly $k$
nonempty leaves. No equivalence between exact and at-most leaf budgets
under a fixed depth bound is needed.

The strict inequality in the rigidity hypothesis is essential to the
argument: equal-color pairs can have squared distance exactly $34$, and
the boundary pair $D_0,L_2$ has squared distance $34$. We have proved a
non-strict lower bound $\gstar$, not rigidity at radius $\gstar$ or an
impossibility result for that factor itself. We also do not restrict
centers to input points; that restriction changes the optimum and is not
the numerical model analyzed here. Repeated coordinate values are
intentional and are covered by the threshold argument with attained
interval endpoints. The input points themselves are distinct.

Thus the factor-$2$ sharpness question has a negative answer in the plane,
even for unweighted integer points. Whether there exist universal
constants $C,H$ for which every planar instance has an explanation with at
most $k$ nonempty leaves, depth at most $H L(k+1)$, and radius at most
$C\OPTe(X,k)$ remains unresolved by this result.

\section{Lean verification and reproducibility}\label{sec:lean}

The associated formal development proves the complete infinite family,
including arbitrary real thresholds, arbitrary Euclidean centers,
nonempty-leaf counting, both optimum equalities, and arbitrarily large
logarithmic-depth obstructions. It consists of seven modules under
\lean{Ladder/} and the entry point \lean{Ladder.lean}. The following
correspondence identifies the principal declarations; every name is in
the \lean{Ladder} namespace.
\begin{center}
\small
\begin{tabular}{@{}p{0.43\linewidth}p{0.51\linewidth}@{}}
\toprule
Mathematical statement & Lean declaration(s)\\
\midrule
Distinct points; $|X_k|=4k$ &
\lean{point_injective}, \lean{card_points}\\[3pt]
Color separation & \lean{same_color_separated}\\[3pt]
Partition rigidity & \lean{rigidity}\\[3pt]
Clean cuts and depth lower bound &
\lean{clean_choice}, \lean{Tree.explains_depth}\\[3pt]
Explicit radius-one tree &
\lean{Tree.optimal_depth}, \lean{Tree.optimal_budget},
\lean{Tree.optimal_radius}\\[3pt]
Arbitrary-partition lower bound &
\lean{assignment_cost_ge_one}, \lean{point_set_cost_ge_one}\\[3pt]
Both attained optima & \lean{ladder_both_optima}\\[3pt]
Theorem~\ref{thm:main} &
\lean{ladder_theorem}, \lean{ladder_both_optima}\\[3pt]
Lemma~\ref{lem:log} & \lean{logarithmic_lt_linear_unbounded}\\[3pt]
Corollary~\ref{cor:log} & \lean{ladder_obstruction_unbounded},
\lean{no_factor_below_unbounded}\\[3pt]
Universal factor-$2$ refutation & \lean{no_factor_two}\\
\bottomrule
\end{tabular}
\end{center}

The plane is represented by a pair of real coordinates, and its distance
is defined explicitly as $\sqrt{(x-x')^2+(y-y')^2}$; the product
max-metric is not used. The formal point enumeration swaps offset
coordinates at odd indices. If $s$ is the type number used in
\eqref{eq:color}, its formal type number is $s+2e_j$ modulo four. The
formal color $3j+(s+2e_j)$ modulo four therefore agrees with $j+s$ modulo
four. This enumeration change preserves both the underlying set and the
coloring used here.

Tree evaluation returns a complete branch path, so distinct leaves remain
distinct even if their centers coincide. The budget counts the image of
the actual input under this evaluation. The checked depth argument covers
trivial tests directly, rather than assuming a pruned tree. The ordinary
lower bound quantifies over an arbitrary label type and counts only labels
used by the data; it has no tree premise. The two optimum definitions use
infima, and their values are established using attained least feasible
radii. Finally, \lean{ceilLog} is \lean{Nat.clog 2};
\lean{ceilLog_characterization} proves
$L(n)\le h\Longleftrightarrow n\le2^h$. This is the exact integer ceiling
of the binary logarithm on the positive inputs used by the theorem.

The pinned toolchain is \lean{leanprover/lean4:v4.27.0}; the pinned mathlib
revision is
\begin{center}
\small\lean{a3a10db0e9d66acbebf76c5e6a135066525ac900}.
\end{center}
The project's \lean{lake-manifest.json} fixes the remaining dependency
revisions. With this toolchain and the supplied manifest, a portable build
procedure, run from the Lean project directory, is:
\begin{verbatim}
lake exe cache get
lake build
lake env lean Ladder.lean
\end{verbatim}
The final command prints the transitive axiom dependencies as well as the
main declaration signatures. The artifact metadata records the project's
repository-relative location, exact source hashes, and the archived
successful verification logs; the commands above do not depend on the
original machine's absolute paths.

The accepted verification record dated 14 October 2026 contains a fresh
compilation of all eight authored modules and an independent fresh
reproduction from a separate source snapshot. All nineteen transitive
\texttt{\#print axioms} queries report only \lean{propext},
\lean{Classical.choice}, and \lean{Quot.sound}. The authored development
uses no \lean{sorry}, \lean{admit}, newly postulated mathematical axiom,
\lean{native_decide}, or external computational certificate. The finite
arithmetic cases are checked proof terms, and the numerical experiments
are not premises of the theorems. The import audit records source and
object hashes for 3,274 imported modules and the pinned dependency
repositories. Existing dependency caches were reused; a complete rebuild
of all library dependencies is not claimed. Formal verification establishes
the stated mathematics, not bibliographic priority or a solution to the
larger-constant question.

\end{document}